\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\Q}{\mathcal Q}
\newcommand{\Pc}{\mathcal P}
\newcommand{\Fib}{\mathrm{Fib}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\begin{document}
\title{Five conjectures of Elizalde, Troyka, and Zhuang on $r$-Stirling permutations and consecutive patterns}
\hypersetup{pdftitle={Five conjectures of Elizalde, Troyka, and Zhuang on r-Stirling permutations and consecutive patterns},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 26 December 2026}
\maketitle
\begin{abstract}
Elizalde, Troyka, and Zhuang posed several conjectures about $r$-Stirling permutations and about permutations that avoid the consecutive pattern $213$ or, more generally, $2134\cdots m$. We prove five of them. Three give the number of $r$-Stirling permutations with an extreme number of ascent-plateaus or left ascent-plateaus. The other two count the permutations that avoid the consecutive pattern $213$ and whose inverse has $n-2$ descents, and the permutations that avoid the consecutive pattern $2134\cdots m$ and whose inverse has no peaks. The proofs are formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $r\ge2$ and $k\ge1$. An \emph{$r$-Stirling permutation} of order $k$ is a word $\rho=\rho_1\rho_2\cdots\rho_{rk}$ with $r$ copies of each of the letters $1,\dots,k$ such that no letter between two copies of $a$ is smaller than $a$. Let $\Q_{r,k}$ be the set of these words. An \emph{ascent-plateau} of $\rho$ is an index $i\ge2$ with $\rho_{i-1}<\rho_i=\rho_{i+1}$. The \emph{left ascent-plateaus} are the ascent-plateaus and, if $\rho_1=\rho_2$, the index $1$.

A permutation $\pi=\pi_1\cdots\pi_n$ \emph{avoids} the consecutive pattern $\sigma$ of length $m$ if no factor $\pi_i\pi_{i+1}\cdots\pi_{i+m-1}$ has the same relative order as $\sigma$. A \emph{descent} of $\pi$ is an index $i$ with $\pi_i>\pi_{i+1}$, and a \emph{peak} is an index $i$ with $2\le i\le n-1$ and $\pi_{i-1}<\pi_i>\pi_{i+1}$.

Elizalde, Troyka, and Zhuang \cite{etz} studied the consecutive pattern $2134\cdots m$ with the cluster method. They proved that the inverses of the $2134\cdots(r+1)$-clusters that consist of $k$ overlapping occurrences of the pattern, which form a set $\Pc_{r,k}$ of permutations of length $rk+1$, are equinumerous with the words in $\Q_{r,k}$, and that peaks and left peaks on $\Pc_{r,k}$ have the same distributions as ascent-plateaus and left ascent-plateaus on $\Q_{r,k}$ \cite[Theorem~1.1]{etz}. They posed the following statements as Conjectures 5.2--5.6 (Conjecture~5.4, which is part (c) of Theorem~\ref{thm:stirling}, is stated there for $k\ge2$). The Fibonacci numbers are defined by $\Fib_0=0$, $\Fib_1=1$, and $\Fib_n=\Fib_{n-1}+\Fib_{n-2}$.

\begin{theorem}\label{thm:stirling}
Let $r\ge2$ and $k\ge1$.
\begin{enumerate}
\item[\textup{(a)}] The number of words in $\Q_{r,k}$ with exactly one ascent-plateau is $(3^k-2k-1)r/4$.
\item[\textup{(b)}] The number of words in $\Q_{r,k}$ with exactly $k$ left ascent-plateaus is $\prod_{j=1}^{k-1}((r-2)j+1)$.
\item[\textup{(c)}] The number of words in $\Q_{3,k}$ with exactly $k-1$ left ascent-plateaus is $k!\binom k2$.
\end{enumerate}
The same numbers count the permutations in $\Pc_{r,k}$ with exactly one peak, the permutations in $\Pc_{r,k}$ with exactly $k$ left peaks, and the permutations in $\Pc_{3,k}$ with exactly $k-1$ left peaks.
\end{theorem}

\begin{theorem}\label{thm:fib}
Let $n\ge0$. The number of permutations of length $n$ that avoid the consecutive pattern $213$ and whose inverse has exactly $n-2$ descents is $\Fib_{n+3}-n-2$.
\end{theorem}

\begin{theorem}\label{thm:peak}
Let $m\ge3$ and $n\ge1$. The number of permutations of length $n$ that avoid the consecutive pattern $2134\cdots m$ and whose inverse has no peaks is
\[
 \sum_{j=0}^{\lfloor\frac{n-1}{m-1}\rfloor}(-1)^j\binom{n-(m-2)j-1}{n-(m-1)j-1}2^{n-(m-1)j-1}.
\]
\end{theorem}

The three parts of Theorem~\ref{thm:stirling} are short consequences of recurrences that are already in \cite{etz}. For Theorems~\ref{thm:fib} and~\ref{thm:peak} we encode the permutations by words with two letters. Troyka and Zhuang \cite{tz} proved related formulas for the monotone pattern $12\cdots m$. The remaining conjecture of \cite{etz}, Conjecture~5.7 on real-rootedness, is not treated here.

\section{Stirling permutations}
\begin{proof}[Proof of Theorem~\ref{thm:stirling}]
The last statement follows from (a), (b), and (c) by \cite[Theorem~1.1]{etz}. Let $C_k(t)$ and $\widetilde C_k(t)$ be the generating polynomials of ascent-plateaus and of left ascent-plateaus on $\Q_{r,k}$. Then $C_1=1$, $\widetilde C_1=t$, and by \cite[Corollary~2.8]{etz}
\[
 C_{k+1}=(1+rkt)C_k+2t(1-t)C_k',\qquad \widetilde C_{k+1}=(1+rk)t\widetilde C_k+2t(1-t)\widetilde C_k'.
\]
These recurrences come from the insertion of $r$ consecutive copies of the letter $k+1$. We write $[t^j]$ for the coefficient of $t^j$.

(a) The constant term of $C_k$ is $1$ for all $k$. So the numbers $a_k=[t]C_k$ satisfy $a_1=0$ and $a_{k+1}=3a_k+rk$. The numbers $(3^k-2k-1)r/4$ satisfy the same recurrence.

(b) The degree of $\widetilde C_k$ is at most $k$. So the numbers $b_k=[t^k]\widetilde C_k$ satisfy $b_1=1$ and $b_{k+1}=(1+rk)b_k-2kb_k=((r-2)k+1)b_k$.

(c) Let $r=3$. Then $b_k=k!$ by (b). The numbers $c_k=[t^{k-1}]\widetilde C_k$ satisfy $c_1=0$ and
\[
 c_{k+1}=2kb_k+(1+3k)c_k-2(k-1)c_k=2k\cdot k!+(k+3)c_k .
\]
If $c_k=k!\binom k2$, then $c_{k+1}=k!\bigl(2k+(k+3)\tfrac{k(k-1)}2\bigr)=k!\,\tfrac{k(k+1)^2}2=(k+1)!\binom{k+1}2$.
\end{proof}

\section{\texorpdfstring{The pattern $213$}{The pattern 213} and inverse descents}
\begin{proof}[Proof of Theorem~\ref{thm:fib}]
For $n\le1$ both sides are $0$. Let $n\ge2$. The inverse of $\pi$ has exactly $n-2$ descents if and only if it has exactly one ascent. This means that there is exactly one $v\in\{1,\dots,n-1\}$ such that $v$ is to the left of $v+1$ in $\pi$. Then the letters $1,\dots,v$ appear in $\pi$ in decreasing order, the letters $v+1,\dots,n$ appear in decreasing order, and $v$ is to the left of $v+1$. We encode $\pi$ by the word $w$ in the letters $L$ and $H$ with $w_i=L$ if and only if $\pi_i\le v$. The word determines $v$ and $\pi$. The first letter $L$ is at the position of $v$, and the last letter $H$ is at the position of $v+1$. So the words that we get are all words of length $n$ except the $n+1$ words $H^aL^{n-a}$.

The factor $\pi_i\pi_{i+1}\pi_{i+2}$ has the relative order $213$ if and only if $w_iw_{i+1}w_{i+2}=LLH$. Indeed, $\pi_i<\pi_{i+2}$ means $w_i=L$ and $w_{i+2}=H$, since letters of the same kind decrease from left to right and every $L$ stands for a smaller number than every $H$. If this holds, then $\pi_{i+1}<\pi_i$ means $w_{i+1}=L$.

Let $u_n$ be the number of words of length $n$ in $L$ and $H$ without a factor $LLH$. Then $u_0=1$ and $u_1=2$. For $n\ge2$, the words that start with $H$ are counted by $u_{n-1}$, those that start with $LH$ by $u_{n-2}$, and the only one that starts with $LL$ is $L^n$. So $u_n=u_{n-1}+u_{n-2}+1$, and $u_n=\Fib_{n+3}-1$ by induction. The words $H^aL^{n-a}$ have no factor $LLH$. So the number in the theorem is $u_n-(n+1)=\Fib_{n+3}-n-2$.
\end{proof}

\section{\texorpdfstring{The pattern $2134\cdots m$}{The pattern 2134...m} and inverse peaks}
\begin{proof}[Proof of Theorem~\ref{thm:peak}]
A permutation without peaks is decreasing up to the letter $1$ and increasing from there on. So the inverse of $\pi$ has no peaks if and only if the letters smaller than $\pi_1$ appear in $\pi$ in decreasing order and the letters greater than $\pi_1$ appear in increasing order. This means that for every $i\ge2$, the letter $\pi_i$ is either smaller than all letters before it or greater than all letters before it. We write $w_i=D$ in the first case and $w_i=U$ in the second case. The word $w=w_2\cdots w_n$ determines $\pi$, and every word of length $n-1$ in $D$ and $U$ occurs.

The factor $\pi_i\pi_{i+1}\cdots\pi_{i+m-1}$ has the relative order $2134\cdots m$ if and only if $w_{i+1}w_{i+2}\cdots w_{i+m-1}=DU^{m-2}$: the condition $\pi_{i+1}<\pi_i$ means $w_{i+1}=D$, and for $j\ge2$ the letter $\pi_{i+j}$ is greater than $\pi_i,\dots,\pi_{i+j-1}$ if and only if $w_{i+j}=U$, because a letter marked $D$ is smaller than all letters before it.

So we count the words of length $N=n-1$ without a factor $DU^{l-1}$, where $l=m-1\ge2$. Two different factors of this form in a word do not overlap, since $D$ is only their first letter. There are $\binom{N-(l-1)j}{j}$ ways to choose $j$ disjoint intervals of length $l$ in $\{1,\dots,N\}$, and $2^{N-lj}$ words have the factor $DU^{l-1}$ in all of them. By inclusion--exclusion, the number of words is
\[
 \sum_{j=0}^{\lfloor N/l\rfloor}(-1)^j\binom{N-(l-1)j}{j}2^{N-lj},
\]
and $\binom{N-(l-1)j}{j}=\binom{N-(l-1)j}{N-lj}$. This is the sum in the theorem.
\end{proof}

\section{The formal proof}\label{sec:lean}
\begin{sloppypar}
The theorems are formalized in Lean~4. The files are in the commit \texttt{239e9273967e25}\allowbreak\texttt{c55c7b3c700ca}\allowbreak\texttt{017107606cdec} of the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}. They were compiled with Lean \texttt{v4.36.0} and Mathlib \texttt{v4.36.0} \cite{lean,mathlib}. The main statements are as follows, with some symbols written in ASCII.
\end{sloppypar}
{\small
\begin{verbatim}
theorem conjecture_5_2 {r k : Nat} (hr : 2 <= r) (hk : 1 <= k) :
    4 * ({l | IsStirling r k l /\ ascPlat l = 1}.ncard : Int) =
      (3 ^ k - 2 * k - 1) * r

theorem conjecture_5_3 {r : Nat} (hr : 2 <= r) (k : Nat) :
    {l | IsStirling r k l /\ leftAscPlat l = k}.ncard =
      prod j in Finset.range k, ((r - 2) * j + 1)

theorem conjecture_5_4 {k : Nat} (hk : 1 <= k) :
    {l | IsStirling 3 k l /\ leftAscPlat l = k - 1}.ncard =
      k.factorial * k.choose 2

theorem conjecture_5_5 (n : Nat) :
    {p : Equiv.Perm (Fin n) | not Occurs (pat 3) p /\
      des p^-1 + 2 = n}.ncard + n + 2 = Nat.fib (n + 3)

theorem conjecture_5_6 {m n : Nat} (hm : 3 <= m) (hn : 1 <= n) :
    ({p : Equiv.Perm (Fin n) | not Occurs (pat m) p /\
      pk p^-1 = 0}.ncard : Int) =
      sum j in range ((n - 1) / (m - 1) + 1), (-1) ^ j *
        ((n - (m - 2) * j - 1).choose (n - (m - 1) * j - 1) : Int) *
        2 ^ (n - (m - 1) * j - 1)
\end{verbatim}
}
Here \texttt{IsStirling r k l} says that the word \texttt{l} is an $r$-Stirling permutation of order $k$, and \texttt{ascPlat} and \texttt{leftAscPlat} count its ascent-plateaus and left ascent-plateaus. The proposition \texttt{Occurs (pat m) p} says that \texttt{p} contains the consecutive pattern $2134\cdots m$, and \texttt{des} and \texttt{pk} count descents and peaks. Three of the theorems are in \path{Proofs/StirIns.lean}, and the last two are in \path{Proofs/PermWord.lean}.

The recurrences of \cite[Corollary~2.8]{etz} on $\Q_{r,k}$ are proved in Lean, in the form of recurrences for the coefficients. The set $\Pc_{r,k}$ is not formalized, so the last sentence of Theorem~\ref{thm:stirling} depends on \cite[Theorem~1.1]{etz}. The formal proofs of Theorems~\ref{thm:fib} and~\ref{thm:peak} use subsets of positions in place of words. They count the words for both theorems with one linear recurrence (\texttt{cnt\_succ}) and not with inclusion--exclusion. The file \path{Proofs/Check/Stirling.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.

We searched for earlier proofs on 26 December 2026 (OEIS, GitHub, and the web) and did not find any.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}